\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}\newcommand{\PP}{\mathbf P}\newcommand{\A}{\mathbf A}
\newcommand{\Ql}{\overline{\mathbf Q}_\ell}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\rad}{\operatorname{rad}}\newcommand{\cor}{\operatorname{cor}}
\newcommand{\res}{\operatorname{res}}\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\alb}{\operatorname{alb}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\MC}{\operatorname{MC}}\newcommand{\NFT}{\operatorname{NFT}}
\renewcommand{\hom}{\mathrm{hom}}\newcommand{\new}{\mathrm{new}}
\newcommand{\pr}{\mathrm{pr}}\newcommand{\drop}{\operatorname{drop}}\newcommand{\Swan}{\operatorname{Swan}}
\hypersetup{pdftitle={A generic finite cover of the base of a hyperplane pencil on an even-dimensional abelian variety creates no new algebraic middle classes, so heights after the cover are corestricted heights divided by the degree},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\title{A generic finite cover of the base of a hyperplane pencil on an even-dimensional abelian variety creates no new algebraic middle classes, so heights after the cover are corestricted heights divided by the degree}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}

\begin{document}\maketitle
\begin{abstract}
Let $A$ be an abelian variety of even dimension $n=2m\ge4$ over an algebraically closed field of any characteristic, with a Lefschetz pencil of hyperplane sections whose generic member $Y$ lies over $K=k(t)$. After a finite separable cover $C\to\mathbf P^1$ of degree $N$, unramified over the critical values, with $L=k(C)$, Kahn's height pairing $h_L$ on homologically trivial cycles of codimension $m$ on $Y_L$ is $N$ times $h_K$ on restricted classes plus an unknown form on the kernel of corestriction. We prove that at the geometric generic point of each of the following families every algebraic class in the middle cohomology of the pulled-back pencil comes from the original pencil, so that $h_L(z,w)=N^{-1}h_K(\mathrm{cor}\,z,\mathrm{cor}\,w)$ and the radical of $h_L$ is the preimage of that of $h_K$: all maps $\mathbf P^1\to\mathbf P^1$ of a given degree; all double covers of a given genus; triple covers of genus $g\ge2$ with any given Tschirnhausen bundle; covers of degree $N>2g-2$ by curves of genus $g$ when $N$ is even, or divisible by three with $g\ge2$; and in characteristic two the double covers with prescribed pole orders at two or more points. The new part of the middle cohomology is a middle convolution, in Katz's sense, or a Fourier transform of push-forwards of the variable local system of the pencil, and we show that it has no vector with a finite monodromy orbit. By Tome II.B of our series, $h_L$ is then positive semidefinite in characteristic zero, and for abelian fourfolds in every characteristic under the Hodge standard conjecture together with the equality of numerical and homological equivalence for abelian varieties. For an arbitrary cover of the base of a pencil on an abelian fourfold, we reduce the sign on Albanese-primitive cycles to the sign of the intersection form on the new algebraic classes of the pulled-back pencil killed by its Gysin map to $A\times C$.
\end{abstract}

\section{Introduction}
Let $k$ be an algebraically closed field of characteristic $p\ge0$ and let $A/k$ be an abelian variety of even dimension $n=2m\ge4$. Choose a very ample class $h$ and a Lefschetz pencil of hyperplane sections, with axis $B$, blowup $f:\widetilde A=\operatorname{Bl}_BA\to\PP^1$ and finite set $\Sigma\subset\PP^1$ of critical values; write $Y$ for the generic member, a smooth hypersurface in $A_K$ over $K=k(t)$. On cote~44 of his Montpellier manuscripts Grothendieck proposed in 1964 that if cycles of codimension $m$ on a projective variety restrict to algebraically trivial cycles on the generic member of a hyperplane pencil, the N\'eron--Tate height pairing of the restrictions is the intersection number of the cycles on the ambient variety, with the sign $(-1)^m$ \cite[Theorem~5, cote~44, scan~004]{Grothendieck44}; the positivity of heights would then give the signs that the Hodge standard conjecture predicts. For homologically trivial cycles of codimension $m$ on $Y$, the height in question is Kahn's geometric height pairing $h_K$ \cite{KahnHeight2024}. For an abelian pencil every global extension of such a cycle is admissible, and Tome~II.B of our series computes $h_K$: modulo the image $\mathcal H_0$ of globally homologically trivial cycles it is the orthogonal sum of the intersection forms on the primitive algebraic classes of $A$ and on the axis classes \cite[Theorem~17.3]{TomeIIB}. In characteristic zero it is positive semidefinite with radical exactly $\mathcal H_0$, and for $m=2$ the same holds in every characteristic under the hypothesis (HSA) recalled in Section~\ref{sec-setting} \cite[Corollaries~17.4 and~17.5]{TomeIIB}.

A positivity statement for heights over the function field $K$ of a curve is meant to hold over every finite extension $L/K$ as well, that is, after every finite cover $\pi:C\to\PP^1$. If $\pi$ is separable of degree $N$ and unramified over $\Sigma$, the pulled-back pencil $X_C=\widetilde A\times_{\PP^1}C$ is smooth, and the homologically trivial classes on $Y_L$, $L=k(C)$, split orthogonally into the restrictions of classes over $K$, on which $h_L=N h_K$, and the kernel of corestriction \cite[Proposition~10.1]{E02}. The sign of $h_L$ on that kernel is a new question, and in our paper \cite[Theorem~E]{E02} a special separable double cover $E\to\PP^1$ of the base of a pencil on $E^4$ already makes it indefinite: the kernel contains a plane of signature $(1,1)$. On the cycles $z$ with $\alb_Y(hz)=0$, Zhang's theorem gives the positive sign in characteristic zero for $m=2$ \cite[Theorem~1]{ZhangHeight2010}.

This paper shows that a generic cover adds nothing, in every characteristic, and reduces the case of an arbitrary cover of an abelian fourfold to one intersection form.

\begin{mainthm}\label{thm-A}
Let $A$, $f$, $\Sigma$ and $Y$ be as above, in any characteristic. Let $S$ be one of the following smooth irreducible parameter schemes, with its universal cover $\mathcal C\to\PP^1\times S$, unramified over $\Sigma$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item the maps $\PP^1\to\PP^1$ of degree $N$, for any $N\ge2$ (Corollaries~\ref{cor-rational-tame} and~\ref{cor-rational-all});
\item the double covers by curves of genus $g$, for any $g\ge1$ (Corollaries~\ref{cor-hyperelliptic} and~\ref{cor-double-char2});
\item the triple covers by curves of genus $g\ge2$ with Tschirnhausen bundle $\mathcal O(e)\oplus\mathcal O(f)$, for any $1\le e\le f\le2e$ with $e+f=g+2$, which are all the splitting types; every triple cover of genus $g$ is a specialization of covers with $f-e\le1$ (Theorem~\ref{thm-triple});
\item the covers of degree $N$ by curves of genus $g\ge1$, when $N>2g-2$ and either $N$ is even, or $3\mid N$ and $g\ge2$ (Theorem~\ref{thm-high-degree});
\item in characteristic $2$, the double covers whose Artin--Schreier equation has poles of prescribed odd orders $d_1,\dots,d_s$, $s\ge2$, at points of $\A^1$ (Corollary~\ref{cor-conductor}).
\end{enumerate}
In each case every cover of the stated kind unramified over $\Sigma$ is a member of the family (in (v), every such cover with no pole at $\infty$). Let $F$ be an algebraic closure of $k(S)$, let $C\to\PP^1_F$ be the cover at the geometric generic point, of degree $N$, and put $L=F(C)$ and $K_F=F(t)$. Then every algebraic class in $H^{2m}(X_C,\Q_\ell)$ is pulled back from $\widetilde A_F$, and for all $z,w\in\CH^m(Y_L)_{\hom,\Q}$
\[
 h_L(z,w)=\frac1N\,h_{K_F}(\cor z,\cor w),\qquad \rad h_L=\cor^{-1}(\rad h_{K_F}).
\]
\end{mainthm}

\begin{maincor}\label{cor-C}
In the situation of Theorem~\ref{thm-A} assume that $p=0$, or that $m=2$ and (HSA) holds. Then $h_L$ is positive semidefinite on $\CH^m(Y_L)_{\hom,\Q}$, and its radical is $\cor^{-1}(\mathcal H_0)$, where $\mathcal H_0\subset\CH^m(Y_{K_F})_{\hom,\Q}$ is the image of the homologically trivial cycles of $\widetilde A_F$.
\end{maincor}

The proof of Theorem~\ref{thm-A} concerns the part of the middle cohomology of $X_C$ killed by push-forward to $\widetilde A$, which we call the new part. By the Leray spectral sequence it is $H^{n-1}(A)\otimes H^1(C)$ plus the first cohomology of the variable local system $V$ of the pencil twisted by the trace-zero part of $\pi_*\Ql$ (Proposition~\ref{prop-leray}). In a family of covers the new part is a lisse sheaf on the parameter space, an algebraic class at the geometric generic point has a finite monodromy orbit, and so it suffices to show that the new part has no nonzero vector with finite orbit (Proposition~\ref{prop-criterion}). For a moving tame cyclic cover $u^N=(t^d-s)a(t)$ the new part is Katz's middle convolution of the push-forwards along $t\mapsto t^d$ of $V$ and of the Kummer sheaf of $a$, each twisted by that Kummer sheaf \cite{KatzRLS}; for a moving Artin--Schreier cover $w^p-w=f_0(t)+\lambda(t-a)^{-d}$ it is the Fourier transform of the corresponding push-forwards in the coordinate $(t-a)^{-d}$ \cite{KatzESDE,Laumon87}. In both cases the result is irreducible, by Mackey's criterion when $d\ge2$, and its local monodromy at one point contains a unipotent Jordan block of size at least two (Lemmas~\ref{lem-mc} and~\ref{lem-ft}), so its monodromy is infinite and no nonzero vector has a finite orbit. The universal parameter spaces are reached by restriction: maps of $\PP^1$ by pairs of binary forms, double covers by the equation $y^2+hy=f_2$, triple covers by the correspondence between cubic algebras and binary cubic forms of Deligne and Poonen \cite[Proposition~5.1]{Poonen08}, in the form given by Wood \cite[Theorem~2.1]{Wood11}, and covers of high degree through the tricanonical Hilbert scheme of Deligne and Mumford \cite{DM69}.

\begin{mainthm}\label{thm-B}
Let $A$ be an abelian fourfold, let $\pi:C\to\PP^1$ be a finite separable morphism of degree $N$ from a smooth projective connected curve, unramified over $\Sigma$, and let $i_C:X_C\hookrightarrow A\times C$ be the pulled-back pencil, a smooth ample divisor of class $\lambda=h+N[\mathrm{pt}]$, with $g_C:X_C\to\widetilde A$ the projection. Put
\[
 \mathcal V_C=\Alg^2(X_C)\cap\ker\bigl(i_{C*}:H^4(X_C)\to H^6(A\times C)\bigr)\cap\ker\bigl(g_{C*}:H^4(X_C)\to H^4(\widetilde A)\bigr),
\]
and let $\mathcal H^{\mathrm{Alb}}\subset\CH^2(Y_L)_{\hom,\Q}$ consist of the classes $z$ with $\alb_{Y_L}(hz)=0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $h_L$ is positive semidefinite on $\mathcal H^{\mathrm{Alb}}$, then $\int_{X_C}v^2\ge0$ for every $v\in\mathcal V_C$.
\item Assume (HSA). If $\int_{X_C}v^2\ge0$ for every $v\in\mathcal V_C$, then $h_L$ is positive semidefinite on $\mathcal H^{\mathrm{Alb}}$.
\end{enumerate}
\end{mainthm}

In the proof (Section~\ref{sec-fourfolds}), the height of $z\in\mathcal H^{\mathrm{Alb}}$ becomes the sum of three terms: the self-intersection of a primitive algebraic class on $A\times C$, positive under (HSA); the axis form of the original pencil, multiplied by $N$, positive by the Hodge index theorem on the axis surface; and $\int_{X_C}v^2$ for some $v\in\mathcal V_C$. Theorem~\ref{thm-A} shows that $\mathcal V_C=0$ for the generic covers listed there, and $\mathcal V_C$ lies in the variable part of the new cohomology (Lemma~\ref{lem-variable-kernel}), which gives $\mathcal V_C=0$ also for the generic double cover with a single pole in characteristic $2$ (Corollary~\ref{cor-one-pole}). In the special double cover of \cite[Theorem~E]{E02} the class of negative height is $hD$ with $D$ algebraically trivial, which lies in the Picard summand of the decomposition $\CH^2(Y_L)_{\hom,\Q}=\mathcal H^{\mathrm{Alb}}\perp h\operatorname{Pic}^0(Y_L)_\Q$ of \cite[Proposition~10.2]{E02}, and the class of positive height lies in $\mathcal H^{\mathrm{Alb}}$; Theorem~\ref{thm-B} isolates what a special cover could add to $\mathcal H^{\mathrm{Alb}}$.

\subsection*{What is not proved}
For a special cover, $\mathcal V_C$ need not vanish, and we prove nothing about its sign. Theorem~\ref{thm-A} does not cover generic covers of odd prime degree $N\ge5$ by curves of positive genus, covers of degree $N\le2g-2$ other than double and triple covers, or triple covers of genus one. For the double covers with a single pole in characteristic $2$ it gives no statement, and we show only $\mathcal V_C=0$ there. In positive characteristic and for $m\ge3$ the sign of $h_{K_F}$ itself is open, and Theorem~\ref{thm-A} transports it unchanged to $h_L$.

\subsection*{Relation to other work}
The height pairing and its admissibility are Kahn's \cite{KahnHeight2024}; the comparison of heights under restriction and corestriction, the Albanese decomposition and the indefinite example are in \cite{E02}; the height isometry and its signs are in Tome~II.B \cite{TomeIIB}. The monodromy computations rest on Katz's theory of middle convolution \cite{KatzRLS} and on the Fourier transform of Brylinski, Deligne and Laumon, with Laumon's local Fourier transform, in Katz's formulation \cite{KatzESDE,Laumon87}; the facts about Lefschetz pencils are those of SGA~7 \cite{SGA7II}. The Tschirnhausen bundle of a triple cover and the bound $f\le2e$ go back to Maroni's study of trigonal curves \cite{Maroni46} and Miranda's description of triple covers \cite{Miranda85}; we give the short argument in every characteristic. The results here are new; no claim is made for the cited methods.

\section{The pencil and its heights}\label{sec-setting}
Throughout, $k$ is algebraically closed of characteristic $p\ge0$ and $\ell\ne p$ is a prime. Cohomology is $\ell$-adic; $\Ql$ coefficients are used when sheaves are split by characters. For a smooth curve $T$, a finite set $\Sigma_T\subset T$ and a lisse sheaf $\mathcal V$ on $T-\Sigma_T$, we write $j_*\mathcal V$ for its direct image on $T$ (the middle extension), and $\drop_x$ for the drop of rank at $x$.

Let $A$, $h$, $f:\widetilde A\to\PP^1$, $\Sigma$ and $Y/K$ be as in the introduction, and choose the coordinate $t$ on $\PP^1$ so that $0,\infty\notin\Sigma$. Put $U=\PP^1-\Sigma$, $\mathrm H=H^{n-1}(A,\Q_\ell)$, and let $V$ be the orthogonal complement of the image of $\mathrm H$ in $R^{n-1}f_*\Q_\ell|_U$, the variable local system of the pencil, of rank $r$. Let $C_n=\frac{(2n)!}{n!\,(n+1)!}$ be the $n$-th Catalan number.

\begin{lemma}\label{lem-pencil}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $r=\int_Ah^n-C_n>0$, and $r$ is even.
\item $R^bf_*\Q_\ell$ is a constant sheaf for $b\ne n-1$, and $R^{n-1}f_*\Q_\ell=\mathrm H_{\PP^1}\oplus j_*V$.
\item Every subgroup of finite index of $\pi_1(U)$ acts absolutely irreducibly on $V$. In particular $\Sigma\ne\emptyset$.
\item At each $s\in\Sigma$ the local monodromy of $V$ is a transvection $x\mapsto x\pm\langle x,\delta_s\rangle\delta_s$ with $\delta_s\ne0$. In particular $V$ is tamely ramified, $\drop_s(j_*V)=1$ for $s\in\Sigma$, and $V$ is unramified at every point of $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is the computation in the proof of \cite[Proposition~17.1]{TomeIIB}; we recall it. The fibres $Y_t$ are ample divisors on $A$, and $c(T_A)=1$, so $c(T_{Y_t})=(1+h)^{-1}$ and the $\ell$-adic Euler characteristic of a smooth fibre is $(-1)^{n-1}\int_Ah^n=-\int_Ah^n$. By weak Lefschetz and Poincar\'e duality, $b_i(Y_t)=\binom{2n}{i}$ for $i\le n-2$, $b_i(Y_t)=\binom{2n}{i+2}$ for $i\ge n$, and $b_{n-1}(Y_t)=\binom{2n}{n-1}+r$. Since $\sum_i(-1)^i\binom{2n}i=0$ and $n$ is even, the Euler characteristic of $Y_t$ is $\binom{2n}{n-1}-\binom{2n}n-r=-C_n-r$, whence $r=\int_Ah^n-C_n$. A very ample class has $h^0(h)\ge n+2$, since $A$ is not a linear space, and $\int_Ah^n=n!\,h^0(h)$ by Riemann--Roch and the vanishing of higher cohomology of ample line bundles on $A$; thus $\int_Ah^n\ge n!(n+2)>C_n$. The cup product is alternating on $H^{n-1}(Y_t)$, as $n-1$ is odd, and nondegenerate on $V$ because hard Lefschetz holds on $A$, so $r$ is even.

(b) Abelian varieties satisfy hard Lefschetz, condition (LV) of \cite[XVIII, 5.2.2]{SGA7II}. Since $n$ is even and $r>0$, the pencil satisfies condition (A): $R^bf_*\Q_\ell=\nu_*\nu^*R^bf_*\Q_\ell$ for every $b$, where $\nu:U\hookrightarrow\PP^1$ \cite[XVIII, 5.3.5, Proposition~6.2 and Theorem~6.3]{SGA7II}. For $b\le n-2$ the sheaf $R^bf_*\Q_\ell$ is constant by weak Lefschetz \cite[XVIII, 5.3.3]{SGA7II}. For $b\ge n$ the Gysin maps $H^b(Y_t)\to H^{b+2}(A)(1)$, $t\in U$, are isomorphisms and identify $\nu^*R^bf_*\Q_\ell$ with a constant sheaf, which is its own direct image. For $b=n-1$, $\nu^*R^{n-1}f_*\Q_\ell=\mathrm H\oplus V$ orthogonally, and condition (A) gives the formula.

(c) is \cite[XVIII, Corollaire~6.7.2]{SGA7II} ($n$ even). If $\Sigma$ were empty, $\pi_1(U)=\pi_1(\PP^1)$ would be trivial, and it could not act irreducibly on $V$, of rank $r\ge2$. (d) The Picard--Lefschetz formula \cite[XV, 3.4]{SGA7II} gives the transvection, with the inertia group acting through its tame quotient, and $\delta_s\ne0$ because condition (A) holds \cite[XVIII, Proposition~6.2]{SGA7II}.
\end{proof}

The monodromy arguments below are applied to pencils pulled back along maps $\PP^1\to\PP^1$; we isolate the properties they use.

\begin{definition}\label{def-pencil-type}
A \emph{pencil-type family} over $\PP^1$ is a flat projective morphism $\varphi:X\to\PP^1$ from a smooth projective variety of dimension $n$, with a finite nonempty set $\Sigma_\varphi\subset\PP^1$ over whose complement it is smooth, such that $R^b\varphi_*\Q_\ell$ is constant for $b\ne n-1$ and $R^{n-1}\varphi_*\Q_\ell=\mathrm H_{\PP^1}\oplus j_*V_\varphi$, where $V_\varphi$ is a lisse sheaf of rank $r\ge2$ on $\PP^1-\Sigma_\varphi$ on which every subgroup of finite index of $\pi_1(\PP^1-\Sigma_\varphi)$ acts absolutely irreducibly, and whose local monodromy at each point of $\Sigma_\varphi$ is a nontrivial transvection.
\end{definition}

\begin{lemma}\label{lem-pullback}
The pencil $f$ is a pencil-type family with $\Sigma_f=\Sigma$ and $V_f=V$. If $\varphi$ is a pencil-type family and $\rho:\PP^1\to\PP^1$ is a finite separable morphism unramified over $\Sigma_\varphi$, then $X\times_{\PP^1,\rho}\PP^1\to\PP^1$ is a pencil-type family with $\Sigma=\rho^{-1}(\Sigma_\varphi)$ and variable sheaf $\rho^*V_\varphi$, which is tame and unramified outside $\rho^{-1}(\Sigma_\varphi)$ when $V_\varphi$ is.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lem-pencil}. For the second, the fibre product is smooth: over $\Sigma_\varphi$ it is \'etale over $X$, and elsewhere it is smooth over the smooth curve. Constant sheaves pull back to constant sheaves, and $\rho^*j_*V_\varphi=j_*\rho^*V_\varphi$ because at each point one of $\rho$ and $V_\varphi$ is unramified. Over the open set where $\rho$ is finite \'etale, the image of the fundamental group has finite index, and restriction to a dense open set is surjective on fundamental groups; so a subgroup of finite index of $\pi_1(\PP^1-\rho^{-1}\Sigma_\varphi)$ maps to one of $\pi_1(\PP^1-\Sigma_\varphi)$. The local monodromies at the points over $\Sigma_\varphi$ are unchanged because $\rho$ is \'etale there.
\end{proof}

\subsection{Heights}
Let $\pi:T\to\PP^1$ be a finite separable morphism from a smooth projective connected curve, unramified over $\Sigma$, and put $X_T=\widetilde A\times_{\PP^1}T$, a smooth projective variety fibred over $T$, with generic fibre $Y_{k(T)}$. For $z\in\CH^m(Y_{k(T)})_{\hom,\Q}$ an extension of $z$ is a class in $\CH^m(X_T)_\Q$ restricting to $z$; it is admissible if its intersection with every $m$-dimensional cycle supported in a fibre is zero.

\begin{lemma}\label{lem-admissible}
Every extension of every $z\in\CH^m(Y_{k(T)})_{\hom,\Q}$ is admissible, and $h_{k(T)}(z,w)=(-1)^m\deg(Z\cdot W)$, for extensions $Z,W$ of $z,w$, is a well-defined symmetric pairing: Kahn's geometric height \cite{KahnHeight2024} with the sign convention of \cite[(17.1)]{TomeIIB}.
\end{lemma}

\begin{proof}
Over a smooth fibre the class of an extension restricts to the specialization of the class of $z$, which is zero. At a singular fibre, specialization from the singular fibre to the generic fibre is injective in degree $2m$ \cite[Proposition~17.1]{TomeIIB}, so the class of an extension restricts to zero there too; this local statement transfers from $\widetilde A$ to $X_T$ because $\pi$ is \'etale over $\Sigma$. Hence the class of every extension restricts to zero on every fibre, and every extension pairs to zero with every cycle of dimension $m$ supported in a fibre. Two extensions differ by such a vertical cycle, which pairs to zero with every admissible extension.
\end{proof}

We use \cite[Proposition~10.1]{E02}: for a finite extension $L/K'$ of degree $e$ of function fields of such curves, $h_L(\res x,y)=h_{K'}(x,\cor y)$, $\cor\circ\res=e$, and $\CH^m(Y_L)_{\hom,\Q}=\res\CH^m(Y_{K'})_{\hom,\Q}\perp\ker\cor$.

\subsection*{The hypothesis (HSA)}
(HSA): \emph{for every abelian variety over an algebraically closed field of characteristic $p$, numerical and $\ell$-adic homological equivalence coincide for every $\ell\ne p$, and the Hodge standard conjecture holds for every ample class.} It is used only where a statement says so. It is stated with proof in OpenAI's preprint on the rational Hodge conjecture for CM abelian varieties \cite[Corollaries~8.3 and~8.4]{OpenAI032}; see also Milne's account \cite{MilneReport2026}. For divisors it is the classical Hodge index theorem.

\section{The new part of the middle cohomology after a cover}\label{sec-new}

Let $\varphi:X\to\PP^1$ be a pencil-type family and $\pi:C\to\PP^1$ a finite separable morphism of degree $N$ from a smooth projective connected curve, unramified over $\Sigma_\varphi$. Put $X_C=X\times_{\PP^1}C$ and let $g_C:X_C\to X$ be the projection; it is finite and flat of degree $N$, as a base change of $\pi$, and $X_C$ is smooth projective by the argument of Lemma~\ref{lem-pullback}. Since $g_{C*}g_C^*=N$, the operator $P=N^{-1}g_C^*g_{C*}$ is an idempotent, self-adjoint for the cup product, and
\[
 H^n(X_C)=g_C^*H^n(X)\perp H^n(X_C)^\new,\qquad H^n(X_C)^\new=\ker g_{C*}=\operatorname{im}(1-P).
\]
Let $\mathcal G=\ker(\mathrm{tr}:\pi_*\Ql\to\Ql)$, so that $\pi_*\Ql=\Ql\oplus\mathcal G$ and $H^i(\PP^1,\mathcal G)$ is $0$, $H^1(C,\Ql)$, $0$ for $i=0,1,2$. The sheaf $j_*V_\varphi\otimes\mathcal G$ is the middle extension of its restriction to the open set where both factors are lisse, because at every point one of them is lisse.

\begin{proposition}\label{prop-leray}
\[
 H^n(X_C,\Ql)^\new\cong\bigl(\mathrm H\otimes H^1(C,\Ql)\bigr)\oplus H^1(\PP^1,j_*V_\varphi\otimes\mathcal G).
\]
If $\pi$ is Galois with abelian group $G$, then for each character $\chi$ of $G$ the $\chi$-part, with $\mathcal G_\chi$ the $\chi$-isotypic part of $\pi_*\Ql$, is $\mathrm H\otimes H^1(\PP^1,\mathcal G_\chi)\oplus H^1(\PP^1,j_*V_\varphi\otimes\mathcal G_\chi)$, and $H^n(X_C)^\new$ is the sum of the parts with $\chi\ne1$. For a family $\mathcal C\to\PP^1\times S$ over a smooth connected $k$-scheme $S$, finite flat of degree $N$, with $\mathcal C\to S$ smooth and proper with connected fibres and unramified over $\Sigma_\varphi\times S$, the fibred product $\mathcal X\to S$ is smooth and proper, the new parts form a lisse direct summand $\mathcal E=\ker(Q_*:R^n p_*\Q_\ell\to H^n(X)_S)$ of $R^np_*\Q_\ell$, where $p:\mathcal X\to S$ and $Q:\mathcal X\to X\times S$, and these identifications are compatible with base change in $S$.
\end{proposition}

\begin{proof}
By proper base change $g_{C*}\Q_\ell=\varphi^*\pi_*\Q_\ell$, so $H^n(X_C)=H^n(X,\varphi^*\pi_*\Ql)$, and $g_{C*}$ is induced by the trace. Hence $H^n(X_C)^\new=H^n(X,\varphi^*\mathcal G)$. By the projection formula the Leray spectral sequence of $\varphi$ with coefficients $\varphi^*\mathcal G$ has $E_2^{a,b}=H^a(\PP^1,R^b\varphi_*\Ql\otimes\mathcal G)$. For $b\ne n-1$ the sheaf $R^b\varphi_*\Ql$ is constant, so $E_2^{a,b}=R^b\otimes H^a(\PP^1,\mathcal G)$ vanishes for $a\ne1$. In total degree $n$ only $E_2^{1,n-1}$ survives, and no differential starts or ends there, since $E_2^{a,b}=0$ for $a\ge3$ or $a<0$. Thus $H^n(X_C)^\new=H^1(\PP^1,(\mathrm H\oplus j_*V_\varphi)\otimes\mathcal G)$, which is the formula. The character decomposition follows from $\mathcal G=\bigoplus_{\chi\ne1}\mathcal G_\chi$. In a family, $\mathcal X\to S$ is smooth over the points of $\mathcal C$ above $(\PP^1-\Sigma_\varphi)\times S$ and \'etale over $X\times S$ above $\Sigma_\varphi\times S$; it is proper, $R^np_*\Q_\ell$ is lisse, $Q_*$ and $Q^*$ are maps of lisse sheaves with $Q_*Q^*=N$, and every step above is compatible with base change by proper base change.
\end{proof}

\begin{lemma}\label{lem-orbits}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Let $W$ be a finite-dimensional irreducible representation of a group $\Gamma$ over a field of characteristic zero, with infinite image. No nonzero vector of $W$, or of $W\otimes M$ for a vector space $M$ with trivial action, has a finite $\Gamma$-orbit; nor has any nonzero vector of a finite direct sum of such representations.
\item Let $\sigma:S'\to S$ be a morphism of connected schemes and $\mathcal E$ a lisse sheaf on $S$. If $\sigma^*\mathcal E$ has no nonzero vector with finite orbit under $\pi_1(S')$, then $\mathcal E$ has none under $\pi_1(S)$. The converse holds if $\sigma$ is finite \'etale, or an open immersion with $S$ normal, or has a section.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $v\ne0$ has a finite orbit, its stabilizer has finite index, and so has the normal core $\Gamma_0$ of the stabilizer. The invariants $W^{\Gamma_0}$ are a nonzero $\Gamma$-stable subspace, hence all of $W$, so $\Gamma$ acts through the finite group $\Gamma/\Gamma_0$, a contradiction. For $W\otimes M$ apply this to the components of $v$ along a basis of $M$, and for a direct sum to the components of $v$ in the summands; the projections are equivariant. (b) The group $\pi_1(S')$ acts on the fibre through $\pi_1(S)$. For the converse, the image of $\pi_1(S')$ has finite index, or is everything; an orbit under a subgroup of finite index is finite only if the full orbit is.
\end{proof}

\begin{proposition}\label{prop-criterion}
Let $\mathcal C\to\PP^1\times S$ be a family of covers of degree $N$ as in Proposition~\ref{prop-leray}, for the pencil $\varphi=f$, with $S$ smooth and irreducible. Suppose that $\mathcal E$ has no nonzero vector with finite orbit under $\pi_1(S)$. Let $F$ be an algebraic closure of $k(S)$, $C$ the cover at the geometric generic point, $L=F(C)$ and $K_F=F(t)$. Then every algebraic class in $H^n(X_C,\Q_\ell)$ lies in $g_C^*H^n(\widetilde A_F)$, and for all $z,w\in\CH^m(Y_L)_{\hom,\Q}$
\[
 h_L(z,w)=\tfrac1N\,h_{K_F}(\cor z,\cor w),\qquad \rad h_L=\cor^{-1}(\rad h_{K_F}).
\]
\end{proposition}

\begin{proof}
A cycle on $X_C$ is defined over a finite extension of $k(S)$, so its class in $H^n(X_C)=(R^np_*\Q_\ell)_{\bar\eta}$ is fixed by an open subgroup of $\mathrm{Gal}(F/k(S))$. This group maps onto $\pi_1(S,\bar\eta)$ because $S$ is normal, so the class has a finite orbit under $\pi_1(S)$, and so has its new component, which is therefore zero. Thus $[Z]=P[Z]$ for every algebraic class.

Let $Z,W\in\CH^m(X_C)_\Q$ be extensions of $z,w$; they are admissible by Lemma~\ref{lem-admissible}, applied over $F$. The cycle $Z-N^{-1}g_C^*g_{C*}Z$ has zero cohomology class, so $\deg(Z\cdot W)=N^{-1}\deg(g_C^*g_{C*}Z\cdot W)=N^{-1}\deg(g_{C*}Z\cdot g_{C*}W)$ by the projection formula. The cycles $g_{C*}Z$ and $g_{C*}W$ are extensions of $\cor z$ and $\cor w$ over $\widetilde A_F$, admissible by Lemma~\ref{lem-admissible}. Multiplying by $(-1)^m$ gives the height formula. Since $\cor\circ\res=N$, corestriction maps $\CH^m(Y_L)_{\hom,\Q}$ onto $\CH^m(Y_{K_F})_{\hom,\Q}$; so $h_L(z,\cdot)=0$ if and only if $h_{K_F}(\cor z,\cdot)=0$.
\end{proof}

\section{Tame cyclic covers and middle convolution}\label{sec-mc}
Sheaves have $\Ql$ coefficients, and irreducible means geometrically, that is absolutely, irreducible. Let $N\ge2$ be prime to $p$ and let $\chi$ be a nontrivial character of $\mu_N(k)$ with values in $\Ql^\times$. We use Katz's notation \cite{KatzRLS}, with its numbering as in the corrected manuscript: $\mathcal L_\chi$ is the Kummer sheaf on $\mathbf G_m$, and $\mathcal L_\chi(a)$ its pull-back by a rational function $a$, extended to $\PP^1$ as a middle extension. The category $\mathcal T_\ell$ \cite[5.1.1]{KatzRLS} consists of the sheaves $\mathcal F$ on $\A^1$ that are irreducible middle extensions, tamely ramified at every point of $\PP^1$, with at least two points of $\A^1$ where they are not lisse; an irreducible tame middle extension of generic rank at least two lies in $\mathcal T_\ell$ \cite[Lemma~5.1.2]{KatzRLS}. For $\mathcal F\in\mathcal T_\ell$ the middle convolution $\MC_\chi(\mathcal F)$ lies in $\mathcal T_\ell$ \cite[5.1.4--5.1.5]{KatzRLS}, and its stalk at a point $\tau$ where $\mathcal F$ is lisse is the parabolic cohomology $H^1(\PP^1,j_*(\mathcal F\otimes\mathcal L_\chi(\tau-x)))$, compatibly with base change in $\tau$ \cite[5.1.6--5.1.7]{KatzRLS}. Write $J(\chi,a)$ for $\mathcal L_\chi$ tensored with a unipotent Jordan block of size $a$, as a representation of the inertia group, and $\mathcal F(x)$ for the generic stalk of $\mathcal F$ as a representation of the inertia group $I(x)$ at $x$.

\begin{lemma}\label{lem-mackey}
Let $d\ge1$ be prime to $p$ and $\rho:\A^1_x\to\A^1_v$, $x\mapsto x^d$. Let $\mathcal F$ be an irreducible middle extension on $\A^1_x$, and suppose that for every $\zeta\ne1$ in $\mu_d(k)$ there is a point of $\A^1_x$ at which $\mathcal F$ and $[\zeta]^*\mathcal F$ have non-isomorphic local monodromy. Then $\rho_*\mathcal F$ is an irreducible middle extension on $\A^1_v$ of generic rank $d\operatorname{rank}\mathcal F$, tame wherever $\mathcal F$ is tame above it. If $\mathcal F$ is lisse at $x=\infty$, then $(\rho_*\mathcal F)(\infty)$ is the regular representation of $\mu_d$, through the tame quotient of $I(\infty)$, tensored with $\mathcal F(\infty)$; in particular $I(\infty)$ has nonzero fixed vectors in it.
\end{lemma}

\begin{proof}
For a finite morphism, $\rho_*$ commutes with $j_*$, so $\rho_*\mathcal F$ is the middle extension of its restriction to a dense open set $U\subset\mathbf G_m$ over which $\rho$ is finite \'etale and $\mathcal F$ is lisse. Over $U$, $\rho$ is a Galois cover with group $\mu_d$, so $\rho_*\mathcal F|_U$ is induced from the normal subgroup $\pi_1(\rho^{-1}U)$ of index $d$ in $\pi_1(U)$, and the conjugates of $\mathcal F|_{\rho^{-1}U}$ under $\pi_1(U)$ are the $[\zeta]^*\mathcal F|_{\rho^{-1}U}$. These are pairwise non-isomorphic: an isomorphism over $\rho^{-1}U$ would extend to the middle extensions on $\A^1_x$ and identify all their local monodromies. By Mackey's criterion the induced representation is irreducible; it is semisimple, as its restriction to the normal subgroup of finite index is, and its endomorphisms are the scalars. Ramification indices of $\rho$ divide $d$, which is prime to $p$, so wild inertia acts on $\rho_*\mathcal F$ through its action on $\mathcal F$. At $\infty$, $\rho$ is totally and tamely ramified of index $d$, and $(\rho_*\mathcal F)(\infty)$ is induced from the subgroup of index $d$ of $I(\infty)$ acting on $\mathcal F(\infty)$; for $\mathcal F(\infty)$ trivial this is the stated regular representation.
\end{proof}

\begin{lemma}\label{lem-mc}
Let $\mathcal F\in\mathcal T_\ell$, and suppose that $I(\infty)$ has a nonzero fixed vector in $\mathcal F(\infty)$. Then the local monodromy of $\MC_\chi(\mathcal F)$ at $\infty$ contains a Jordan block $J(\chi,k)$ with $k\ge2$, and on any dense open set where $\MC_\chi(\mathcal F)$ is lisse no nonzero vector has a finite orbit under the fundamental group. If $\mathcal F$ is lisse at $\infty$, of rank $c$, and $\delta$ is the sum of its drops at the points of $\A^1$, then $\MC_\chi(\mathcal F)$ has generic rank $\delta$ and local monodromy $J(\chi,2)^{\oplus c}\oplus J(\chi,1)^{\oplus(\delta-2c)}$ at $\infty$.
\end{lemma}

\begin{proof}
By \cite[Corollary~3.3.6]{KatzRLS} there is a tame representation $M$ of $I(\infty)$, of rank $\delta$, with $\mathcal F(\infty)\cong M/M^{I(\infty)}$ and $\MC_\chi(\mathcal F)(\infty)\cong(M\otimes\mathcal L_\chi)/(M\otimes\mathcal L_\chi)^{I(\infty)}$. Let $\gamma$ generate the tame inertia topologically and let $M_1$ be its generalized eigenspace for the eigenvalue $1$. Then $M^{I(\infty)}=\ker(\gamma-1)\subset M_1$, and the generalized eigenspace for $1$ of $M/M^{I(\infty)}$ is $M_1/\ker(\gamma-1)$; it contains the fixed vectors of $\mathcal F(\infty)$, so it is nonzero, and $\gamma-1$ is a nonzero nilpotent endomorphism of $M_1$. Hence $M_1$ contains a Jordan block $J(1,k)$ with $k\ge2$, which becomes $J(\chi,k)$ in $M\otimes\mathcal L_\chi$. That generalized eigenspace has eigenvalue $\chi(\gamma)\ne1$, so it meets the invariants trivially and maps isomorphically into the quotient. Some power of $\gamma$ acts on it as a nontrivial unipotent automorphism, so the monodromy group of $\MC_\chi(\mathcal F)$ is infinite; the sheaf is irreducible because it lies in $\mathcal T_\ell$, and Lemma~\ref{lem-orbits}(a) applies. If $\mathcal F$ is lisse at $\infty$, then $I(\infty)$ acts trivially on $M/M^{I(\infty)}$, so $(\gamma-1)M\subset\ker(\gamma-1)$ and $\gamma-1$ has rank $\delta-\dim M^{I(\infty)}=c$; thus $M\cong J(1,2)^{\oplus c}\oplus J(1,1)^{\oplus(\delta-2c)}$, and $M\otimes\mathcal L_\chi$ has no invariants, which gives the rank and the local monodromy.
\end{proof}

\begin{theorem}\label{thm-kummer}
Let $\varphi$ be a pencil-type family with $\infty\notin\Sigma_\varphi$ and tame variable sheaf, let $N\ge2$ and $d\ge1$ be prime to $p$, and let $a(t)=\prod_{i=1}^B(t-b_i)^{e_i}$ with distinct $b_i\in\A^1-\Sigma_\varphi$, $1\le e_i<N$, $\gcd(e_i,N)=1$ and $N\mid\sum_ie_i$ (so $B\ne1$). If $d\ge2$, assume that $B\ge2$ and that the $b_i$ are nonzero, lie outside $\mu_d\Sigma_\varphi$ and have pairwise disjoint $\mu_d$-orbits. Let $S$ be the open set of $s\in\A^1$, with $s\ne0$ if $d\ge2$, for which the roots of $t^d=s$ avoid $\Sigma_\varphi\cup\{b_1,\dots,b_B\}$, and for $s\in S$ let $C_s$ be the smooth projective curve with function field $k(t)[u]/(u^N-(t^d-s)a(t))$. Then the $C_s$ form a smooth proper family over $S$ of connected curves of genus
\[
 g=1+\tfrac12\bigl((d+B)(N-1)-N-\gcd(N,d)\bigr),
\]
finite flat of degree $N$ over $\PP^1\times S$ and unramified over $\Sigma_\varphi\times S$, and the new part $\mathcal E$ of the pulled-back family has no nonzero vector with finite orbit under $\pi_1(S)$.
\end{theorem}

\begin{proof}
The curves are connected because $u^N-(t^d-s)a(t)$ is Eisenstein at a root of $t^d-s$, a simple root as $p\nmid d$. At such a root and at each $b_i$, after an \'etale extraction of an $N$-th root of a unit (possible as $p\nmid N$), the local equation is $u^N=z^{e}$ with $\gcd(e,N)=1$, $e=1$ or $e_i$, whose normalization $z=v^N$, $u=v^{e}$ is smooth over $S$. At $\infty$ the order of $(t^d-s)a(t)$ is $-(d+\sum e_i)\equiv-d\pmod N$; after rescaling $u$ by a power of $z=1/t$ and extracting a root of a unit the equation is $w^N=z^{k}$ with $0<k\le N$, $k\equiv-d$, whose normalization consists of $\gcd(N,d)$ smooth branches, each totally ramified of index $N/\gcd(N,d)$. The cover is \'etale elsewhere and these sections are disjoint, so the normalized family is smooth over $S$. Its map to the regular scheme $\PP^1\times S$ is finite with Cohen--Macaulay source and fibres of dimension zero, hence flat \cite[Theorem~23.1]{Matsumura}. Riemann--Hurwitz, with $d+B$ totally and tamely ramified finite points and the ramification at $\infty$, gives the genus.

By Proposition~\ref{prop-leray}, for $\chi\ne1$ the $\chi$-part of $\mathcal E$ is formed from $\mathcal G_\chi=j_*\mathcal L_\chi((t^d-s)a(t))$, after replacing $\chi$ by $\chi^{-1}$ if necessary. Put $M_\chi=j_*\mathcal L_\chi(a)$ and $\mathcal F_\chi=j_*(V_\varphi\otimes\mathcal L_\chi(a))$ on $\A^1_t$, and let $\rho:t\mapsto v=t^d$. Then $\mathcal L_\chi(t^d-s)=\rho^*\mathcal L_\chi(v-s)$, and since $\rho_*$ commutes with middle extension, the projection formula identifies $H^1(\PP^1_t,j_*(\mathcal F_\chi\otimes\mathcal L_\chi(t^d-s)))$ with $H^1(\PP^1_v,j_*(\rho_*\mathcal F_\chi\otimes\mathcal L_\chi(v-s)))$, and likewise for $M_\chi$. As $\mathcal L_\chi(v-s)$ and $\mathcal L_\chi(s-v)$ differ by the constant $\mathcal L_\chi(-1)$, the parabolic description of middle convolution gives
\[
 \mathcal E_\chi\cong\bigl(\mathrm H\otimes\MC_\chi(\rho_*M_\chi)\bigr)\oplus\MC_\chi(\rho_*\mathcal F_\chi)\quad\text{on }S,
\]
where the first summand is absent if $B=0$, for then $d=1$ and $C_s$ is rational. The sheaves $M_\chi$ and $\mathcal F_\chi$ are irreducible and tame, and lisse at $\infty$ because $\chi^{\sum e_i}=1$ and $\infty\notin\Sigma_\varphi$. At $b_1$ their local monodromy is the scalar $\chi^{e_1}\ne1$, as $\gcd(e_1,N)=1$ and $V_\varphi$ is lisse there, while for $\zeta\ne1$ the sheaves $[\zeta]^*M_\chi$ and $[\zeta]^*\mathcal F_\chi$ are lisse at $b_1$, because $\zeta b_1$ is none of the $b_j$ and does not lie in $\Sigma_\varphi$. By Lemma~\ref{lem-mackey}, $\rho_*M_\chi$ and $\rho_*\mathcal F_\chi$ are irreducible tame middle extensions whose local monodromy at $\infty$ has nonzero fixed vectors. They lie in $\mathcal T_\ell$: $\rho_*\mathcal F_\chi$ has rank $dr\ge2$; $\rho_*M_\chi$ has rank $d$, and for $d=1$ it is not lisse at the $B\ge2$ points $b_i$. Lemma~\ref{lem-mc} applies to each of them that occurs, and Lemma~\ref{lem-orbits}(a) to the sum.
\end{proof}

\begin{corollary}\label{cor-rational-tame}
Let $N\ge2$ be prime to $p$, and let $T_N$ be the open subscheme of the space of morphisms $\PP^1\to\PP^1$ of degree $N$ consisting of those unramified over $\Sigma$. Then $T_N$ is smooth, irreducible and nonempty, and the new part of the pencil pulled back along the universal morphism has no nonzero vector with finite orbit under $\pi_1(T_N)$.
\end{corollary}

\begin{proof}
Morphisms of degree $N$ are pairs of binary forms of degree $N$ without common zero, up to a common scalar, an open subscheme of $\PP^{2N+1}$; being unramified over the finite set $\Sigma$ is an open condition. The universal morphism $\PP^1\times T_N\to\PP^1\times T_N$ is finite and flat of degree $N$, by the criterion used above. The family $y\mapsto y^N+s$, $s\notin\Sigma$, is the case $B=0$, $d=1$ of Theorem~\ref{thm-kummer} for $\varphi=f$, and maps into $T_N$. Lemma~\ref{lem-orbits}(b) concludes.
\end{proof}

\begin{corollary}\label{cor-hyperelliptic}
Let $p\ne2$ and $g\ge1$. Let $B_g$ be the open subscheme of the affine space of ordered $(2g+2)$-tuples $(\ell_0,\dots,\ell_{2g+1})$ of linear forms in two variables whose zeros are $2g+2$ distinct points of $\PP^1-\Sigma$, and $\mathcal C\to\PP^1\times B_g$ the double cover $y^2=\prod_i\ell_i$ in the total space of $\mathcal O(g+1)$. Then $B_g$ is smooth and irreducible, every double cover of genus $g$ unramified over $\Sigma$ is a member, and the new part has no nonzero vector with finite orbit under $\pi_1(B_g)$.
\end{corollary}

\begin{proof}
$B_g$ is open in an affine space. A double cover of $\PP^1$ by a curve of genus $g$ in characteristic $\ne2$ is branched at $2g+2$ distinct points and is the square root of the corresponding section of $\mathcal O(2g+2)$, unique up to isomorphism because $\operatorname{Pic}\PP^1$ has no $2$-torsion. Setting $\ell_0=T-sZ$, $\ell_i=T-b_iZ$ for $1\le i\le2g$ and $\ell_{2g+1}=Z$ gives the case $N=2$, $d=1$, $B=2g$, $e_i=1$ of Theorem~\ref{thm-kummer}, as a family $S\to B_g$; Lemma~\ref{lem-orbits}(b) concludes.
\end{proof}

\section{Artin--Schreier covers and the Fourier transform}\label{sec-ft}
Let $p>0$, let $\psi:\F_p\to\Ql^\times$ be a nontrivial additive character, and for $\alpha\in\F_p$ let $\mathcal L_\psi(\alpha f)$ be the Artin--Schreier sheaf of a rational function $f$, extended as a middle extension. A sheaf $\mathcal G$ on $\A^1$ is an irreducible Fourier sheaf if it is an irreducible middle extension not geometrically isomorphic to any $\mathcal L_\psi(cx)$ \cite[7.3.5--7.3.6]{KatzESDE}. Its naive Fourier transform is $\NFT_\psi(\mathcal G)=R^1\pr_{2!}(\pr_1^*\mathcal G\otimes\mathcal L_\psi(xy))$, with stalk $H^1_c(\A^1,\mathcal G\otimes\mathcal L_\psi(yx))$ at $y$ \cite[7.3.3]{KatzESDE}. For $W=\NFT_\psi(\mathcal G)$, $W(0)$ is its generic stalk as a representation of $I(0)$ and $W_0$ its stalk at $0$.

\begin{lemma}\label{lem-ft}
Let $\mathcal G$ be an irreducible Fourier sheaf on $\A^1$, tamely ramified at $\infty$, such that $I(\infty)$ has a nonzero fixed vector in $\mathcal G(\infty)$. Then $W=\NFT_\psi(\mathcal G)$ is an irreducible Fourier sheaf, lisse on $\mathbf G_m$, whose local monodromy at $0$ contains a unipotent Jordan block of size at least two, and no nonzero vector of $W|_{\mathbf G_m}$ has a finite orbit under $\pi_1(\mathbf G_m)$. If $\mathcal G$ is lisse at $\infty$, of rank $c$, and $\delta=\sum_{x\in\A^1}\bigl(\Swan_x(\mathcal G)+\drop_x(\mathcal G)\bigr)$, then $W$ has generic rank $\delta$ and local monodromy $J(1,2)^{\oplus c}\oplus J(1,1)^{\oplus(\delta-2c)}$ at $0$.
\end{lemma}

\begin{proof}
By the theorem of Brylinski, Deligne and Laumon \cite[Theorem~7.3.8(3)]{KatzESDE}, $W$ is an irreducible Fourier sheaf, in particular a middle extension, so $W_0=W(0)^{I(0)}$; and $\mathcal G$, being a Fourier sheaf, is elementary \cite[7.3.4--7.3.5]{KatzESDE}. All $\infty$-slopes of $\mathcal G$ are zero, so $W$ is lisse at $y\ne0$, where all $\infty$-slopes of $\mathcal G\otimes\mathcal L_\psi(yx)$ equal one \cite[Lemma~7.3.9(3)]{KatzESDE}. By Laumon's local Fourier transform \cite[Corollary~7.4.3.1 and Theorem~7.4.4(2)--(3)]{KatzESDE}, $W(0)/W_0\cong\mathrm{FT}^{\mathrm{loc}}_\psi(\infty,0)(\mathcal G(\infty))$, and this local transform takes each tame summand $J(\chi,k)$ to $J(\bar\chi,k)$; so $W(0)/W_0$ is tame, and its unipotent part, the image of the unipotent part of $\mathcal G(\infty)$, is nonzero. As $I(0)$ acts trivially on $W_0$, its wild part acts unipotently on $W(0)$, hence trivially, being pro-$p$. Let $\gamma$ generate the tame inertia and $W_1$ be its generalized eigenspace for $1$ on $W(0)$. Then $W_0=\ker(\gamma-1)\subset W_1$ and $W_1/W_0$ is the unipotent part of $W(0)/W_0$, which is nonzero; so $\gamma-1$ is a nonzero nilpotent endomorphism of $W_1$, which gives a Jordan block of size at least two. The monodromy is therefore infinite, and Lemma~\ref{lem-orbits}(a) applies. If $\mathcal G$ is lisse at $\infty$, $W$ has generic rank $\delta$ \cite[Lemma~7.3.9(2)]{KatzESDE}, $W(0)/W_0$ is trivial of rank $c$, so $(\gamma-1)W(0)\subset W_0$ and $\gamma-1$ has rank $c$, which is the stated form.
\end{proof}

\begin{lemma}\label{lem-as-charts}
Let $S$ be a smooth $k$-scheme, $Z$ a smooth curve over $S$ with a section $P$ cut out by a local coordinate $z$, and $\Phi$ a rational function on $Z$ that near $P$ equals $c\,z^{-d}u$, with $c$ a unit on $S$ and $u$ a regular function with $u|_P=1$, where $d=1$, or $p=3$ and $d=2$, or $p=2$ and $d$ is odd. Then near $P$ the normalization of $Z$ in $w^p-w=\Phi$ is smooth over $S$, has a single point above each point of $P$, with $z$ equal to a unit times $v^p$ for a local coordinate $v$, and the different exponent there is $(p-1)(d+1)$.
\end{lemma}

\begin{proof}
For $d=1$ put $v=1/w$: the closure is $z(1-v^{p-1})=cv^p u$, that is $z(1-v^{p-1})-cv^pu=0$, whose derivative in $z$ at $z=v=0$ is $1$, as $u$ is regular. For $p=3$, $d=2$ put $v=zw$: the closure is $v^3-z^2v=czu$, with derivative $-c$ in $z$ at the origin. For $p=2$, $d=2b+1$ put $v=z^{b+1}w$: the closure is $v^2-z^{b+1}v=czu$, with derivative $-c$ in $z$ at the origin. In each case the closure is smooth over $S$ at the origin, and it is the normalization there. Comparing valuations, $z$ is a unit times $v^p$, so the point is totally ramified with $v$ a local coordinate, and implicit differentiation gives $\operatorname{ord}_v(dz/dv)=(p-1)(d+1)$: for $d=1$, $dz/dv$ is a unit times $v^{2p-2}$; for $p=3$, $d=2$, it is a unit times $z^2$; for $p=2$, $d=2b+1$, a unit times $z^{b+1}$.
\end{proof}

\begin{theorem}\label{thm-as}
Let $\varphi$ be a pencil-type family, $a\in\A^1-\Sigma_\varphi$, and $d\ge1$, where $d=1$, or $p=3$ and $d=2$, or $p=2$ and $d$ is odd. Let $f_0\in k(t)$ be regular at $a$, with its poles outside $\Sigma_\varphi$, each simple, or, when $p=3$, of order at most two, or, when $p=2$, of odd order. If $d\ge2$, assume that $f_0$ is regular at $\infty$ and either has a pole, the coordinates $x=1/(t-a)$ of its poles having pairwise disjoint $\mu_d$-orbits, or is constant, no $\zeta\ne1$ in $\mu_d$ mapping $\Sigma_{\varphi,a}=\{1/(\sigma-a):\sigma\in\Sigma_\varphi\}$ to itself. For $\lambda\in\mathbf G_m$ let $C_\lambda$ be the smooth projective curve with function field $k(t)[w]/(w^p-w-f_0(t)-\lambda(t-a)^{-d})$. Then the $C_\lambda$ form a smooth proper family over $\mathbf G_m$ of connected curves of genus $\frac{p-1}2\bigl(d-1+\sum_P(d_P+1)\bigr)$, the sum over the poles $P$ of $f_0$, of orders $d_P$; it is finite flat of degree $p$ over $\PP^1\times\mathbf G_m$ and unramified over $\Sigma_\varphi$. The variable part of its new part has no nonzero vector with finite orbit under $\pi_1(\mathbf G_m)$; if $d=1$ or $f_0$ has a pole, neither has the whole new part $\mathcal E$.
\end{theorem}

Here the variable part is the summand $H^1(\PP^1,j_*V_\varphi\otimes\mathcal G)$ of Proposition~\ref{prop-leray}, which is a lisse direct summand of $\mathcal E$ in families: the decomposition $R^{n-1}\varphi_*\Q_\ell=\mathrm H_{\PP^1}\oplus j_*V_\varphi$ is canonical, because on the smooth locus $\mathrm H_{\PP^1}$ is the subsheaf of invariants of the fundamental group and $V_\varphi$, irreducible of rank at least two, is its only complement stable under the fundamental group.

\begin{proof}
The pole of $f_0+\lambda(t-a)^{-d}$ at $a$ has order $d$, prime to $p$, so this function is not of the form $y^p-y$ and $C_\lambda$ is connected of degree $p$. Lemma~\ref{lem-as-charts} applies at $a$, with $c=\lambda$, and at each pole of $f_0$, with constant leading coefficient, and the cover is \'etale elsewhere; so the normalized family is smooth, and flat as in Theorem~\ref{thm-kummer}. Riemann--Hurwitz with the different exponents of Lemma~\ref{lem-as-charts} gives $2g-2=-2p+(p-1)\bigl(d+1+\sum_P(d_P+1)\bigr)$, which is the genus formula.

The group $\F_p$ acts by $w\mapsto w+c$, and for $\alpha\in\F_p^\times$ the $\psi_\alpha$-isotypic part of $\pi_*\Ql$ is $j_*\mathcal L_\psi(\alpha(f_0+\lambda(t-a)^{-d}))$ for a suitable labelling. Put $x=1/(t-a)$, let $\iota_a$ be this change of coordinate, $\rho:x\mapsto v=x^d$, and
\[
 \mathcal G_\alpha=j_*\mathcal L_\psi\bigl(\alpha f_0(a+1/x)\bigr),\qquad\mathcal F_\alpha=j_*\bigl(\iota_a^*V_\varphi\otimes\mathcal L_\psi(\alpha f_0(a+1/x))\bigr)\quad\text{on }\A^1_x.
\]
Both are lisse at $x=\infty$, since $f_0$ is regular at $a$ and $a\notin\Sigma_\varphi$. The variable term is $\mathcal L_\psi(\alpha\lambda x^d)=\rho^*\mathcal L_\psi(\alpha\lambda v)$, wild at $x=\infty$ with Swan conductor $d$, so the twisted sheaves have no inertia invariants at $x=\infty$, and their cohomology on $\PP^1_x$ is compactly supported cohomology on $\A^1_x$. By Proposition~\ref{prop-leray}, the projection formula for $\rho$ and proper base change,
\[
 \mathcal E_\alpha\cong[\lambda\mapsto\alpha\lambda]^*\bigl(\mathrm H\otimes\NFT_\psi(\rho_*\mathcal G_\alpha)\oplus\NFT_\psi(\rho_*\mathcal F_\alpha)\bigr)\big|_{\mathbf G_m},
\]
the second summand being the variable part. By Lemma~\ref{lem-mackey}, $\rho_*\mathcal G_\alpha$ and $\rho_*\mathcal F_\alpha$ are tame at $\infty$ with nonzero inertia invariants there; it remains to see that they are irreducible Fourier sheaves. For $d=1$ this is clear: $\mathcal F_\alpha$ is irreducible of rank $r\ge2$, and $\mathcal G_\alpha$, if $f_0$ is not constant, has rank one and a wild point in $\A^1_x$ (if $f_0$ is constant and $d=1$, $C_\lambda$ is rational and the first summand is absent). Let $d\ge2$. If $f_0$ has a pole, its coordinate $x_P\ne0$ is a wild point of $\mathcal G_\alpha$ and of $\mathcal F_\alpha$, while for $\zeta\ne1$ the point $\zeta x_P$ is not a pole, so $[\zeta]^*\mathcal G_\alpha$ and $[\zeta]^*\mathcal F_\alpha$ are tame at $x_P$. If $f_0$ is constant, $\mathcal F_\alpha=\iota_a^*V_\varphi$ has nontrivial local monodromy exactly at $\Sigma_{\varphi,a}$, and $[\zeta]^*\mathcal F_\alpha$ exactly at $\zeta^{-1}\Sigma_{\varphi,a}\ne\Sigma_{\varphi,a}$. So Lemma~\ref{lem-mackey} makes $\rho_*\mathcal F_\alpha$ irreducible, of rank $dr$, and, if $f_0$ has a pole, also $\rho_*\mathcal G_\alpha$, of rank $d$; for constant $f_0$ only the variable part is claimed. None of these sheaves is isomorphic to an $\mathcal L_\psi(cv)$, which is lisse on $\A^1$ of rank one. Lemma~\ref{lem-ft} and Lemma~\ref{lem-orbits}(a) conclude.
\end{proof}

\begin{corollary}\label{cor-rational-all}
In any characteristic $p>0$ and for every $N\ge2$, the conclusion of Corollary~\ref{cor-rational-tame} holds.
\end{corollary}

\begin{proof}
Write $N=Mp^e$ with $p\nmid M$. Start with the family $t=x_0^M+s_0$ of Theorem~\ref{thm-kummer} ($B=0$, $d=1$), or with the identity if $M=1$, over $S_0$, and append $e$ steps $x_{j-1}=(x_j^p-x_j)/s_j$, $s_j\in\mathbf G_m$, over $S_j=S_{j-1}\times\mathbf G_m$. Each step is \'etale over $\A^1$ and maps $\infty$ alone to $\infty$; so the composite, a morphism of degree $N$ over $S_e$, is unramified over $\Sigma$. Let $X_j$ be the pencil pulled back to the $x_j$-line, a pencil-type family by Lemma~\ref{lem-pullback}, with critical set in $\A^1$. Pull-back and trace split the new part of the $j$-th composite as the pull-back of the new part of the $(j-1)$-st, plus the kernel $\mathcal E_j$ of push-forward along the last step. In the coordinate $1/x_{j-1}$ the last step is $w^p-w=s_j/(1/x_{j-1})$, the case $d=1$, $a=0$, $f_0=0$ of Theorem~\ref{thm-as} for the family $X_{j-1}$; so the restriction of $\mathcal E_j$ to each fibre of $S_j\to S_{j-1}$ has no nonzero vector with finite orbit, and neither has $\mathcal E_j$. The projection $S_j\to S_{j-1}$ has a section, so the pull-back of the earlier new part has none either, by induction and Lemma~\ref{lem-orbits}(b). The composite family maps to $T_N$, which is smooth, irreducible and nonempty as before; Lemma~\ref{lem-orbits}(b) concludes.
\end{proof}

\begin{corollary}\label{cor-double-char2}
Let $p=2$ and $g\ge1$. Let $U_g$ be the open subscheme of $H^0(\PP^1,\mathcal O(g+1))\oplus H^0(\PP^1,\mathcal O(2g+2))$ of pairs $(h,f_2)$ for which the double cover $y^2+hy=f_2$, the spectrum of the algebra $\mathcal O\oplus\mathcal O(-g-1)$, is smooth, connected and unramified over $\Sigma$. Then $U_g$ is smooth, irreducible and nonempty, every double cover of genus $g$ unramified over $\Sigma$ is a member, and the new part has no nonzero vector with finite orbit under $\pi_1(U_g)$.
\end{corollary}

\begin{proof}
The family is proper and flat over the affine space; smoothness, geometric connectedness and the unramified condition are open, and the genus is $g$ because $\chi(\mathcal O_C)=\chi(\mathcal O)+\chi(\mathcal O(-g-1))=1-g$. If $\pi:C\to\PP^1$ is a double cover of genus $g$, then $\pi_*\mathcal O_C/\mathcal O$ is a line bundle of degree $-g-1$, the extension splits since $H^1(\PP^1,\mathcal O(g+1))=0$, and the multiplication is a monic relation $y^2+hy=f_2$ of the stated kind. Theorem~\ref{thm-as} with $p=2$, $d=1$, $a=0$ and $f_0(t)=t+\sum_{j=1}^{g-1}c_j/(t-b_j)$, with $c_j\ne0$ and distinct $b_j\notin\Sigma\cup\{0\}$, gives a family of genus $g$, the poles of $f_0$ being $\infty$ and the $b_j$. With $H_0(t)=t\prod_j(t-b_j)$ and $y=H_0w$ its equation becomes $y^2+H_0y=H_0^2(f_0+\lambda/t)$, a polynomial of degree at most $2g+1$. After homogenizing, it defines curves in $U_g$: above each zero of $H_0$ and above $\infty$ the function $y$, a unit times $H_0w$, is a local coordinate of $C_\lambda$ by Lemma~\ref{lem-as-charts}, so these curves are smooth and equal to the $C_\lambda$, and we obtain a family $\mathbf G_m\to U_g$. Lemma~\ref{lem-orbits}(b) concludes.
\end{proof}

In characteristic $2$ a double cover is $w^2-w=f$, and replacing $w$ by $w+\beta$ changes $f$ by $\beta^2-\beta$. This removes the terms of even degree in $1/(t-b)$ from the polar part of $f$ at each pole $b$, top degree first, and any constant; what remains at each pole is an odd polynomial in $1/(t-b)$ whose degree, the pole order, does not depend on the choices. For odd $d_1,\dots,d_s$ let $R_{\mathbf d}$ be the space of the data $(b_i,P_i)_{1\le i\le s}$ with distinct $b_i\in\A^1-\Sigma$ and $P_i$ an odd polynomial of degree $d_i$ without constant term, and consider the double covers $w^2-w=\sum_iP_i(1/(t-b_i))$. So every double cover in characteristic $2$ with pole orders $d_1,\dots,d_s$ at points of $\A^1-\Sigma$, and no pole at $\infty$, is a member, of genus $g=-1+\frac12\sum_i(d_i+1)$.

\begin{corollary}\label{cor-conductor}
Let $p=2$, $s\ge1$, and let $d_1,\dots,d_s$ be odd. The space $R_{\mathbf d}$ is smooth and irreducible, and the universal double cover over it is a smooth family. The variable part of its new part has no nonzero vector with finite orbit under $\pi_1(R_{\mathbf d})$; if $s\ge2$, neither has the whole new part.
\end{corollary}

\begin{proof}
$R_{\mathbf d}$ is open in an affine space, and the family is smooth by Lemma~\ref{lem-as-charts}, the leading coefficients of the $P_i$ being units on $R_{\mathbf d}$. Put $d=d_1$ and choose $a\in\A^1-\Sigma$ such that no $\zeta\ne1$ in $\mu_d$ maps $\Sigma_{f,a}=\{1/(\sigma-a)\}$ to itself. This excludes finitely many $a$: if $\zeta\Sigma_{f,a}=\Sigma_{f,a}$, the homothety $t\mapsto a+\zeta^{-1}(t-a)$ permutes $\Sigma$ by a permutation $\tau\ne1$, and for each $\zeta$ and $\tau$ one equation $a+\zeta^{-1}(\sigma-a)=\tau(\sigma)$ with $\tau(\sigma)\ne\sigma$ determines $a$. If $s\ge2$, choose $b_2,\dots,b_s\in\A^1-(\Sigma\cup\{a\})$ whose coordinates $1/(b_i-a)$ have pairwise disjoint $\mu_d$-orbits, and put $f_0=\sum_{i\ge2}(t-b_i)^{-d_i}$; if $s=1$ put $f_0=0$. The family of Theorem~\ref{thm-as} for these data, with $\varphi=f$, is the family $\lambda\mapsto(a,\lambda X^{d};b_i,X^{d_i})$ in $R_{\mathbf d}$, and Lemma~\ref{lem-orbits}(b) concludes.
\end{proof}

For $s=1$ the curves $w^2-w=\lambda(t-a)^{-d}$ are all isomorphic to $C_1$, by $t-a\mapsto\mu(t-a)$ with $\mu^d=\lambda$, so the summand $\mathrm H\otimes H^1(C_\lambda)$ of the new part becomes constant after the finite \'etale base change $\mu\mapsto\mu^d$ and, for $d\ge3$, has nonzero vectors with finite orbit; Corollary~\ref{cor-one-pole} uses only the variable part.

\section{Triple covers}\label{sec-triple}
For a triple cover $\pi:C\to\PP^1$ by a smooth connected curve, the Tschirnhausen bundle is $E_\pi=(\pi_*\mathcal O_C/\mathcal O)^\vee$. By the theorem of Deligne and Poonen \cite[Proposition~5.1]{Poonen08}, \cite[Theorem~2.1]{Wood11}, cubic algebras over any scheme correspond, compatibly with base change and in every characteristic, to binary cubic forms $(E,\phi)$, with $E$ locally free of rank two, $\phi\in\Sym^3E\otimes\det E^{-1}$ and $\mathcal C/\mathcal O\cong E^\vee$. Locally, with $\phi=(a_0x^3+a_1x^2y+a_2xy^2+a_3y^3)\otimes(x\wedge y)^\vee$, the algebra has a basis $1,\omega,\theta$ with
\[
 \omega\theta=-a_0a_3,\qquad\omega^2=-a_0a_2+a_1\omega-a_0\theta,\qquad\theta^2=-a_1a_3+a_3\omega-a_2\theta
\]
\cite[(1), p.~1074]{Wood11}.

\begin{theorem}\label{thm-triple}
Let $g\ge2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every triple cover of $\PP^1$ by a smooth connected curve of genus $g$ has $E_\pi\cong\mathcal O(e)\oplus\mathcal O(f)$ with $1\le e\le f\le2e$ and $e+f=g+2$.
\item For every such pair $(e,f)$, the triple covers with a framing $E_\pi\cong\mathcal O(e)\oplus\mathcal O(f)$, unramified over $\Sigma$, form a nonempty open subscheme $U_{e,f}$ of the affine space $H^0(\PP^1,\Sym^3E\otimes\det E^{-1})$, and the new part of the pencil pulled back to the universal cover over $U_{e,f}$ has no nonzero vector with finite orbit.
\item Every triple cover of genus $g$ unramified over $\Sigma$ with $f-e\ge2$ is the special member of a family of such covers, over a smooth connected curve, whose other members have $f-e$ smaller by two; so every triple cover of genus $g$ unramified over $\Sigma$ is a specialization of covers with $f-e\le1$, which are the members of the irreducible family over $U_{e,f}$ for $(e,f)=(\lfloor\frac{g+2}2\rfloor,\lceil\frac{g+2}2\rceil)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Write $E_\pi=\mathcal O(e)\oplus\mathcal O(f)$ with $e\le f$. As $H^0(\mathcal O_C)=k$ and $H^1(\PP^1,\mathcal O)=0$, $H^0(E_\pi^\vee)=0$, so $e\ge1$; Euler characteristics give $e+f=g+2$. The bundle of coefficients is
\[
 \Sym^3E\otimes\det E^{-1}=\mathcal O(2e-f)\oplus\mathcal O(e)\oplus\mathcal O(f)\oplus\mathcal O(2f-e),
\]
with $a_0$ in the first summand. If $f>2e$ then $a_0=0$ and at the generic point $\omega(\omega-a_1)=0$ in the field $k(C)$, although neither factor vanishes, $1,\omega,\theta$ being linearly independent over $k(t)$. So $f\le2e$.

(b) The affine space has dimension $2g+8$, because all four degrees are nonnegative, and the conditions defining $U_{e,f}$ (smoothness and geometric connectedness of the fibre, and no ramification over $\Sigma$) are open. It suffices to give a family of covers over a smooth curve with $E_\pi\cong\mathcal O(e)\oplus\mathcal O(f)$ framed over the whole curve and whose new part has no nonzero vector with finite orbit: the base change property of the correspondence turns the framed family into a morphism from the curve to $U_{e,f}$, the new part is a lisse summand over $U_{e,f}$ by Proposition~\ref{prop-leray}, and Lemma~\ref{lem-orbits}(b) concludes. For a Kummer equation $u^3=F(t)$, with $F$ of degree $D$ and zeros of orders $e_x$ prime to $3$, an element $\beta u^i$ with $\beta\in k(t)$ and $i\in\{1,2\}$ is integral over $\mathcal O_{\PP^1}$ exactly when $v_x(\beta)\ge-\lfloor ie_x/3\rfloor$ at each zero $x$ of $F$, $v_\infty(\beta)\ge\lceil iD/3\rceil$, and $\beta$ is regular at the other points; for an Artin--Schreier equation $w^3-w=\Phi$ with poles of orders $d_x\in\{1,2\}$, the terms $\beta_jw^j$, $0\le j\le2$, have valuations $3v_x(\beta_j)-jd_x$ above a pole, distinct modulo $3$, so $\beta_0+\beta_1w+\beta_2w^2$ is integral exactly when $v_x(\beta_j)\ge\lceil jd_x/3\rceil$ at each pole and the $\beta_j$ are regular at the other points, where the cover is \'etale with basis $1,w,w^2$. In the families below these conditions involve only fixed points, so the summands $\mathcal O\oplus\mathcal L_1u\oplus\mathcal L_2u^2$, or $\mathcal O\oplus\mathcal L_1w\oplus\mathcal L_2w^2$, frame $\pi_*\mathcal O_C$ over the whole parameter curve.

If $f<2e$, put $q_1=2e-f-1\ge0$ and $q_2=f-e\ge0$, so that $g=2q_1+3q_2$. If $p\ne3$, take the family of Theorem~\ref{thm-kummer} with $N=3$, $d=1$, $B=g$, exponents $1,2$ at $q_1$ pairs of points and $1,1,1$ at $q_2$ triples of points; then $D=1+3q_1+3q_2$, the moving zero has exponent $1$, and the integrality conditions give $\mathcal L_1=\mathcal O(-q_1-q_2-1)$ and $\mathcal L_2=\mathcal O(-q_1-2q_2-1)$, the latter from the $q_1$ points of exponent two and the order $2q_1+2q_2+1$ at $\infty$. If $p=3$, take the family of Theorem~\ref{thm-as} with $d=1$, $a=0$ and $f_0$ a sum of $q_1$ simple and $q_2$ double polar parts at fixed points of $\A^1-(\Sigma\cup\{0\})$, so that its genus is $2q_1+3q_2=g$; the conditions give $\mathcal L_1=\mathcal O(-D_1)$ with $D_1$ the $q_1+q_2+1$ poles, including $0$, and $\mathcal L_2=\mathcal O(-D_2)$ with $D_2$ the simple poles plus twice the double poles, of degree $q_1+2q_2+1$. In both cases $E_\pi\cong\mathcal O(q_1+q_2+1)\oplus\mathcal O(q_1+2q_2+1)=\mathcal O(e)\oplus\mathcal O(f)$.

If $f=2e$, then $g=3e-2$ and $e\ge2$. If $p\ne3$, take the family of Theorem~\ref{thm-kummer} with $N=d=3$, $B=3e-3$ and all $e_i=1$, the $b_i$ chosen as required there; its genus is $B+1=3e-2$, all $3e$ finite branch points have exponent $1$, $D=3e$, and $\infty$ is unramified, so $\mathcal L_1=\mathcal O(-e)$ and $\mathcal L_2=\mathcal O(-2e)$. If $p=3$, take the family of Theorem~\ref{thm-as} with $d=2$, $a=0$ and $f_0=\sum_{j=1}^{e-1}c_j(t-b_j)^{-2}$, with $c_j\ne0$ and $b_j\in\A^1-(\Sigma\cup\{0\})$ whose coordinates $1/b_j$ have pairwise disjoint orbits under $x\mapsto-x$; its genus is $\frac22(2-1+3(e-1))=3e-2$, all $e$ poles, including $0$, are double, and $\mathcal L_1=\mathcal O(-e)$, $\mathcal L_2=\mathcal O(-2e)$. In both cases $E_\pi\cong\mathcal O(e)\oplus\mathcal O(2e)$.

(c) Let $E=\mathcal O(e)\oplus\mathcal O(f)$ with $f-e\ge2$ be the bundle of a cover as in (a). The sections $x$ of $\mathcal O(1)$ and $y^{f-e-1}$ of $\mathcal O(f-e-1)$, without common zero, give an exact sequence $0\to\mathcal O(e)\to\mathcal O(e+1)\oplus\mathcal O(f-1)\to\mathcal O(f)\to0$ with nonzero class $\xi$. The extensions with class $s\xi$, $s\in\A^1$, form a bundle $\mathcal E$ on $\PP^1\times\A^1$ with $\mathcal E_0=E$ and $\mathcal E_s\cong\mathcal O(e+1)\oplus\mathcal O(f-1)$ for $s\ne0$. Since $f\le2e$, all degrees in $\Sym^3\mathcal E_s\otimes\det\mathcal E_s^{-1}$ are nonnegative and its $H^1$ vanishes; by cohomology and base change \cite[III, Theorem~12.11]{Hartshorne} the cubic form of the given cover extends over a neighbourhood of $0$, and the corresponding covers are smooth, connected and unramified over $\Sigma$ near $0$. So every cover with $f-e\ge2$ is the special member of a family over a smooth connected curve whose other members have a bundle with $f-e$ smaller by two. Repeating, every cover is a specialization of covers with $f-e\le1$; those are exactly the covers with $E_\pi\cong\mathcal O(\lfloor\frac{g+2}2\rfloor)\oplus\mathcal O(\lceil\frac{g+2}2\rceil)$, that is the members of the family over $U_{e,f}$ for that pair, which is irreducible as an open subscheme of an affine space. This proves (c).
\end{proof}

\section{Composite covers and covers of high degree}\label{sec-high}
\begin{proposition}\label{prop-composite}
Let $M\ge1$. For every $g\ge1$, and for every $g\ge2$, there are smooth irreducible schemes $S$ with families of covers $C\to\PP^1$ unramified over $\Sigma$, of degree $2M$ and genus $g$, and of degree $3M$ and genus $g$ respectively, whose new part has no nonzero vector with finite orbit.
\end{proposition}

\begin{proof}
Let $S_1$ be the parameter scheme of Corollary~\ref{cor-rational-tame} or~\ref{cor-rational-all} for degree $M$ (a point if $M=1$), restricted to the explicit families of their proofs. After shrinking $S_1$, fix finitely many points of the source line, to serve as branch points, outside the pulled-back critical set for all points of $S_1$, together with one further allowed value $c$ of the moving branch point. Over the source line take the double cover of Corollary~\ref{cor-hyperelliptic} or~\ref{cor-double-char2} of genus $g$ (Theorem~\ref{thm-kummer} or~\ref{thm-as}), or a triple family with $d=1$ from the proof of Theorem~\ref{thm-triple}(b), of genus $g$ and with $f<2e$, with its moving parameter $s$; the pairs $(s_1,s)$ with $s$ allowed form a smooth irreducible $S_2$, and $s=c$ gives a section of $S_2\to S_1$. The new part of the composite is the pull-back of the new part of the first step plus the kernel of push-forward along the second. The first has no nonzero vector with finite orbit because $\pi_1(S_2)\to\pi_1(S_1)$ is surjective; the second has none because its restriction to each fibre of $S_2\to S_1$ is the new part of a family of Theorem~\ref{thm-kummer} or~\ref{thm-as} for a pencil-type family (Lemma~\ref{lem-pullback}).
\end{proof}

\begin{theorem}\label{thm-high-degree}
Let $g\ge1$ and $N>2g-2$ with $N$ even, or $3\mid N$ and $g\ge2$. Let $U_{g,N}$ be the scheme of data $(C,P_1,\dots,P_N,s_0,s_1,\varepsilon)$: a smooth projective curve of genus $g$ with a framing $\varepsilon$ (a tricanonical embedding if $g\ge2$; an origin and a Weierstrass equation if $g=1$), distinct points $P_i$, and two sections of $\mathcal O(\sum P_i)$ without common zero whose quotient is unramified over $\Sigma$. Then $U_{g,N}$ is smooth and irreducible, every cover of degree $N$ by a curve of genus $g$ unramified over $\Sigma$ occurs in it, and the new part has no nonzero vector with finite orbit.
\end{theorem}

\begin{proof}
For $g\ge2$, the smooth tricanonically embedded curves of genus $g$ form a smooth irreducible scheme with a universal curve \cite[\S1, Corollary~(1.7), and \S3]{DM69}; for $g=1$ the Weierstrass coefficients with nonzero discriminant form an open subscheme of $\A^5$, and every curve of genus one with a chosen point has a Weierstrass equation \cite[Proposition~III.3.1]{Silverman}. The ordered configurations of $N$ distinct points form a smooth scheme over these with irreducible fibres. Since $N>2g-2$, $H^1(C,\mathcal O(D))=0$ for $D=\sum P_i$, so the sections of $\mathcal O(D)$ form a vector bundle of rank $N+1-g$ \cite[III, Theorem~12.11]{Hartshorne}; pairs without common zero and with the unramified condition form an open subscheme of the sum of two copies. Such a pair defines a finite flat morphism $C\to\PP^1$ of degree $N$. Conversely a separable cover of degree $N$ has a target value over which it is unramified, whose fibre gives $D$ with $\pi^*\mathcal O(1)\cong\mathcal O(D)$, and the two coordinate sections; a cover unramified over the nonempty set $\Sigma$ is separable.

By Proposition~\ref{prop-composite} there is a family of covers of degree $N$ and genus $g$ over a smooth irreducible $S$ whose new part has no nonzero vector with finite orbit. After shrinking $S$, choosing a target value unramified for all its members, passing to the finite \'etale cover ordering the fibre over that value, and choosing framings on a dense open set, we obtain a morphism to $U_{g,N}$ from a scheme $S'$ over which the property persists by Lemma~\ref{lem-orbits}(b). Over $U_{g,N}$ the operator $1-N^{-1}Q^*Q_*$ cuts out the new part as a lisse summand (Proposition~\ref{prop-leray}), and a vector with finite orbit there would restrict to one on $S'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-A} and Corollary~\ref{cor-C}]
Corollaries~\ref{cor-rational-tame}, \ref{cor-rational-all}, \ref{cor-hyperelliptic}, \ref{cor-double-char2}, \ref{cor-conductor} and Theorems~\ref{thm-triple}, \ref{thm-high-degree} give the absence of nonzero vectors with finite orbit for the five kinds of families, and Proposition~\ref{prop-criterion} turns it into the statements of Theorem~\ref{thm-A}. For Corollary~\ref{cor-C}, the pencil base-changed to $F$ is a Lefschetz pencil of $A_F$, and $h_{K_F}$ is positive semidefinite with radical $\mathcal H_0$: in characteristic zero by \cite[Corollary~17.4]{TomeIIB}, and for $m=2$ under (HSA) because the ambient form is positive definite under (HSA) and the axis form is positive definite in every characteristic \cite[Corollaries~17.4 and~17.5]{TomeIIB}. The formula of Theorem~\ref{thm-A} transports this to $h_L$.
\end{proof}

\section{Abelian fourfolds: the sign after an arbitrary cover}\label{sec-fourfolds}
Let $m=2$, let $\pi:C\to\PP^1$ be as in Theorem~\ref{thm-B}, of degree $N$, and put $M=A\times C$, $X=X_C$, $i=i_C$, $e=[\mathrm{pt}]\in H^2(C)$ pulled back to $M$, and $\lambda=h+Ne$. The incidence $X$ is the zero locus in $M$ of the section $s_0\otimes\pi^*T_1-s_1\otimes\pi^*T_0$ of $\mathcal O_A(h)\boxtimes\pi^*\mathcal O(1)$, where $s_0,s_1$ define the pencil and $T_0,T_1$ are the homogeneous coordinates of $\PP^1$; it is a smooth divisor of class $\lambda$, and $\lambda$ is ample.

\subsection{The algebraic Lefschetz inverse on $M$}
Hard Lefschetz makes $L_\lambda:H^4(M)\to H^6(M)$ an isomorphism. Its inverse is induced by an algebraic correspondence. Let $J=(L_h^2:H^2(A)\to H^6(A))^{-1}$ and $J_3=(L_h:H^3(A)\to H^5(A))^{-1}$. They are induced by algebraic correspondences: K\"unnemann proves that for a symmetric ample divisor the powers of the Lefschetz operator are isomorphisms between the Chow--K\"unneth summands of Deninger and Murre, with inverses given by correspondences \cite[Theorem~5.2, p.~96]{Kunnemann1993}, and in cohomology $L_h$ equals the Lefschetz operator of the symmetric ample class $\frac12(h+[-1]^*h)$, because $[-1]^*$ is the identity on $H^2(A)$. The same theorem makes the inverse of $L_\theta^{\gamma-1}:H^1(J)\to H^{2\gamma-1}(J)$ algebraic for a Jacobian $J$ of dimension $\gamma$ with theta divisor $\theta$, which we use in Lemma~\ref{lem-fixed}. Write an element of $H^6(M)$ in K\"unneth components as $(x,y,ze)$ with $x\in H^6(A)$, $y\in H^5(A)\otimes H^1(C)$, $z\in H^4(A)$, and put $b=Jx$, $c=J(hz)$. Then
\[
 L_\lambda^{-1}(x,y,ze)=\bigl(hb+N^{-1}(z-hc),\ (J_3\otimes1)y,\ (c-Nb)e\bigr):
\]
indeed $h(z-hc)=0$, so multiplication by $h+Ne$ returns $x$, $y$ and $N(hb+N^{-1}(z-hc))+h(c-Nb)=z$ in the last component. The K\"unneth projectors of $C$ (given by a point and the diagonal) and those of $A$, the Chow--K\"unneth projectors of Deninger and Murre \cite[p.~86]{Kunnemann1993}, are algebraic, so this is an algebraic correspondence. Likewise $L_\lambda^3:H^2(M)\to H^8(M)$ has an algebraic inverse; we use only that it is an isomorphism.

\subsection{The decomposition of the middle cohomology of $X$}
Put $V_X=\ker(i_*:H^4(X)\to H^6(M))$ and $r_X=L_\lambda^{-1}i_*$. Since $i_*i^*=L_\lambda$, $r_Xi^*=1$, and the projection formula gives
\[
 H^4(X)=i^*H^4(M)\perp V_X,
\]
an orthogonal decomposition by algebraic projectors. By weak Lefschetz, $i_*:H^6(X)\to H^8(M)$ is injective, so for $v\in V_X$ the relation $i_*(\lambda v)=\lambda i_*v=0$ gives $\lambda|_Xv=0$: variable classes are primitive.

Let $X_0=\widetilde A$, $M_0=A\times\PP^1$, $i_0:X_0\hookrightarrow M_0$, and $g=g_C:X\to X_0$. The operator $N^{-1}g^*g_*$ is an algebraic self-adjoint idempotent preserving $V_X$, because $i_*g^*=(1\times\pi)^*i_{0*}$ and $i_{0*}g_*=(1\times\pi)_*i_*$. Hence
\[
 \Alg^2(X)\cap V_X=g^*\bigl(\Alg^2(X_0)\cap\ker i_{0*}\bigr)\perp\mathcal V_C.
\]
A middle class of the blowup $X_0=\operatorname{Bl}_BA$ is uniquely $\sigma^*z+\epsilon_*\varpi^*w$ with $z\in H^4(A)$ and $w\in H^2(B)$, where $\sigma:X_0\to A$ is the blow-down, $\epsilon:B\times\PP^1\to X_0$ the exceptional divisor and $\varpi:B\times\PP^1\to B$ the projection, and $i_{0*}(\sigma^*z+\epsilon_*\varpi^*w)=(hz+\kappa_*w)+z\,[\mathrm{pt}]$, with $\kappa:B\hookrightarrow A$. Such a class is algebraic only if $w=-\varpi_*\epsilon^*(\epsilon_*\varpi^*w)$ is. So the first summand is $g^*\epsilon_*\varpi^*$ of $A_B=\{w\in\Alg^1(B):\kappa_*w=0\}$, and since the normal bundle of the exceptional divisor has degree $-1$ on its rulings and $g^*$ multiplies intersection numbers by $N$, its form is $w\mapsto-N\int_Bw^2$. For $w\in A_B$, $\int_Bw\cdot h|_B=\int_A\kappa_*w\cdot h=0$, so the Hodge index theorem on the surface $B$, with numerical and homological equivalence equal for divisors, makes this form positive definite.

\subsection{The variable part}
\begin{lemma}\label{lem-variable-kernel}
On $H^4(X)^\new$, the Gysin map $i_*$ is injective on the summand $\mathrm H\otimes H^1(\PP^1,\mathcal G)$ of Proposition~\ref{prop-leray} and vanishes on the variable summand $H^1(\PP^1,j_*V\otimes\mathcal G)$. In particular $\mathcal V_C$ lies in the variable summand.
\end{lemma}

\begin{proof}
As in the proof of Proposition~\ref{prop-leray}, push-forward along $X\to X_0$ and $M\to M_0$ identifies the new parts with $H^4(X_0,f^*\mathcal G)$ and $H^6(M_0,\pr_2^*\mathcal G)$, and $i_*$ with the Gysin map of $i_0$ with these coefficients. That Gysin map comes from a morphism $Rf_*\Q_\ell\to R\pr_{2*}\Q_\ell(1)[2]$ over $\PP^1$, so it respects the Leray spectral sequences, which on both sides reduce to their terms $E_2^{1,\bullet}$, as $H^a(\PP^1,\mathcal G)=0$ for $a\ne1$ and the sheaves $R^b\pr_{2*}\Q_\ell=H^b(A)_{\PP^1}$ are constant. On $E_2^{1,3}$ it is induced by the relative Gysin map $R^3f_*\Q_\ell\to H^5(A)_{\PP^1}$. Over $U$ this is the Gysin map $H^3(Y_t)\to H^5(A)$ of the fibres, which is $L_h$ on the image of $H^3(A)$, an isomorphism, and is zero on $V_t$ by definition of $V$; a map from $j_*V$ to a constant sheaf that vanishes on $U$ is zero. This gives both assertions, and $\mathcal V_C\subset\ker i_*\cap H^4(X)^\new$.
\end{proof}

\subsection{The fixed term}
\begin{lemma}\label{lem-fixed}
Let $a\in\Alg^2(M)$ with $\lambda^2a=0$. Then $a=\beta_0+(h\alpha-2N\alpha e)+\eta$ with $\beta_0\in H^4(A)$, $h\beta_0=0$, $\alpha\in H^2(A)$, $h^3\alpha=0$ and $\eta\in H^3(A)\otimes H^1(C)$, $h^2\eta=0$, all algebraic, and
\[
 \int_Ma^2\lambda=N\int_A\beta_0^2-3N\int_Ah^2\alpha^2+\int_{A\times C}\eta^2h.
\]
Under (HSA) each term is nonnegative and vanishes only when the component vanishes.
\end{lemma}

\begin{proof}
Write $a=\beta+\eta+\gamma e$ in K\"unneth components; each is algebraic. The components of $\lambda^2a=(h^2+2Nhe)a$ give $h^2\beta=0$, $h^2\eta=0$ and $h^2\gamma+2Nh\beta=0$. The Lefschetz decomposition $\beta=\beta_0+h\alpha+h^2c$ and $h^2\beta=0$ give $c=0$, and then $\gamma=-2N\alpha$ because $L_h^2:H^2(A)\to H^6(A)$ is injective. Expanding $a^2\lambda$ and keeping the component in $H^8(A)\otimes H^2(C)$ gives the formula; the mixed terms vanish by degree or because $h\beta_0=0$. Under (HSA) the Hodge index signs on $A$ give $\int\beta_0^2>0$ and $-\int h^2\alpha^2>0$ for nonzero primitive classes in codimensions two and one. For $\eta$, if $C$ has genus $\gamma_C=0$ then $\eta=0$. Otherwise let $\iota:C\to J=J(C)$ be an Abel map and $\theta$ the theta class. The map $R=(\gamma_C-1)!\,(L_\theta^{\gamma_C-1})^{-1}\iota_*:H^1(C)\to H^1(J)$ satisfies $R\,\iota^*=1$, because $\iota_*\iota^*x=x\cdot\iota_*[C]$ and $\iota_*[C]=\theta^{\gamma_C-1}/(\gamma_C-1)!$ by Poincar\'e's formula; as $\iota^*$ is an isomorphism on $H^1$, $R$ is its inverse. It is algebraic by K\"unnemann's theorem, and $R\otimes1$ lifts $\eta$ to an algebraic $w\in H^1(J)\otimes H^3(A)$ with $h^2w=0$ and $(\iota\times1)^*w=\eta$. For $H=\theta+h$ on $J\times A$ one has $H^{\gamma_C+1}w=0$, since every term contains $h^2$ or $\theta^{\gamma_C}H^1(J)=0$; so $w$ is primitive of codimension two on the abelian variety $J\times A$ of dimension $\gamma_C+4$, and (HSA) gives $\int w^2H^{\gamma_C}>0$ for $w\ne0$. Poincar\'e's formula gives $\int_{J\times A}w^2H^{\gamma_C}=\gamma_C\int w^2\theta^{\gamma_C-1}h=\gamma_C!\int_{C\times A}\eta^2h$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm-B}}
(b) Let $z\in\mathcal H^{\mathrm{Alb}}$ with extension $Z$ on $X$, admissible by Lemma~\ref{lem-admissible}. For a divisor $D$ on $X$ put $\ell(D)=\deg(Z\cdot\lambda|_X\cdot D)$. Admissibility makes $\ell$ vanish on vertical divisors, so it is a function of $D_Y$; for $D_Y\in\operatorname{Pic}^0(Y_L)$ it is the height of $z$ against $hD_Y$, which vanishes because $\mathcal H^{\mathrm{Alb}}\perp h\operatorname{Pic}^0(Y_L)$ \cite[Proposition~10.2]{E02}. So $\ell$ is a linear form on $\mathrm{NS}(Y_L)_\Q$, and there is a rational one-cycle $W_Y$ with $\ell(D)=\deg(D_Y\cdot W_Y)$. Let $j:Y_L\hookrightarrow A_L$; by weak Lefschetz $j_*:H^4(Y)\to H^6(A)$ and $j^*:H^2(A)\to H^2(Y)$ are isomorphisms, and $U_Y=j^*(L_h^2)^{-1}j_*W_Y$ is an algebraic divisor class with $h\,U_Y=W_Y$ in cohomology, hence numerically. Close $U_Y$ to a divisor $U$ on $X$, let $u$ be its intersection with a fibre of $X\to C$, and put $\delta=Z-u$. Then $\delta$ is an admissible extension of $z$, $\deg\delta^2=\deg Z^2$ because $u^2=0$ and $Z\cdot u=0$ ($z$ is homologically trivial on the fibres), and $\deg(\delta\cdot\lambda|_X\cdot D)=0$ for every divisor $D$. The class $c=(L_\lambda^3)^{-1}(\lambda i_*\delta)\in H^2(M)$ is algebraic and satisfies $\int_Mc\,d\,\lambda^3=\deg(\delta\cdot\lambda|_X\cdot i^*d)=0$ for every algebraic divisor class $d$; by the Hodge index theorem for divisors this form is nondegenerate on algebraic classes, so $c=0$, hence $\lambda i_*\delta=0$ and, by injectivity of $i_*$ on $H^6(X)$, $\lambda|_X\delta=0$. Write $[\delta]=i^*a+v_{\mathrm{old}}+v$ with $a\in\Alg^2(M)$, $v_{\mathrm{old}}$ in the first summand above and $v\in\mathcal V_C$. Variable classes are primitive, so $i^*(\lambda a)=0$, and applying $i_*$ gives $\lambda^2a=0$. Therefore
\[
 h_L(z,z)=\deg\delta^2=\int_Ma^2\lambda-N\int_Bw^2+\int_Xv^2,
\]
with $v_{\mathrm{old}}=g^*\epsilon_*\varpi^*w$, because the three summands are mutually orthogonal and $\int_X(i^*a)^2=\int_Ma^2\lambda$. The first term is nonnegative under (HSA) by Lemma~\ref{lem-fixed}, the second is nonnegative, and the third is nonnegative by assumption.

(a) Let $v\in\Alg^2(X)\cap V_X$ be the class of $\gamma\in\CH^2(X)_\Q$. Its restriction $\gamma_Y$ is homologically trivial: for $a\in H^2(A)$, $\int_Y\gamma_Y\cdot j^*a=\int_Mk_*v\cdot[\mathrm{pt}_C]\cdot a=0$, and $j^*H^2(A)=H^2(Y)$. For $D\in\operatorname{Pic}^0(Y_L)_\Q$ with a closure $\widetilde D$, $[\widetilde D]\in H^2(X)=i^*H^2(M)$, so $h_L(\gamma_Y,hD)=\int_Xv\,\lambda|_X[\widetilde D]=0$ since $i_*v=0$. Write $\gamma_Y=z_0+hD_\gamma$ with $z_0\in\mathcal H^{\mathrm{Alb}}$ \cite[Proposition~10.2]{E02}; then $h_L(hD_\gamma,hD_\gamma)=0$, and the negative definiteness of the height on $h\operatorname{Pic}^0(Y_L)$ modulo the $L/k$-trace \cite[Proposition~10.2]{E02} puts $D_\gamma$ in the trace subgroup. Restriction $\operatorname{Pic}^0_{A_L}\to\operatorname{Pic}^0_{Y_L}$ is an isogeny, as weak Lefschetz identifies their Tate modules, so the trace is the constant $\operatorname{Pic}^0_A$ up to isogeny and, rationally, $D_\gamma$ is the restriction of some $D_0\in\operatorname{Pic}^0(A)_\Q$. The cycle $\gamma'=\gamma-\lambda|_X\cdot(D_0\times C)|_X$ has the same class $v$, because $D_0$ is algebraically trivial, and restricts to $z_0$. So $h_L(z_0,z_0)=\int_Xv^2$, and semipositivity on $\mathcal H^{\mathrm{Alb}}$ gives $\int_Xv^2\ge0$, in particular on $\mathcal V_C$.\qed

\begin{corollary}\label{cor-one-pole}
Let $p=2$, let $d\ge3$ be odd, and let $C\to\PP^1_F$ be the double cover at the geometric generic point of the space $R_{(d)}$ of Corollary~\ref{cor-conductor} with $s=1$. Then $\mathcal V_C=0$. Consequently, if (HSA) holds, $h_L$ is positive semidefinite on $\mathcal H^{\mathrm{Alb}}$.
\end{corollary}

\begin{proof}
The variable summand is a lisse direct summand of the new part over $R_{(d)}$ with no nonzero vector of finite orbit (Corollary~\ref{cor-conductor}). An element of $\mathcal V_C$ is an algebraic class, so it has a finite orbit, as in the proof of Proposition~\ref{prop-criterion}, and it lies in the variable summand by Lemma~\ref{lem-variable-kernel}; so it is zero. Theorem~\ref{thm-B}(b), over $F$, gives the second assertion.
\end{proof}

\begin{remark}
Under (HSA), the proof of (b) shows more: if the form on $\mathcal V_C$ is positive definite, then $h_L(z,z)>0$ for every $z\in\mathcal H^{\mathrm{Alb}}$ whose extension $\delta$ has nonzero class. For the generic covers of Theorem~\ref{thm-A}, and in Corollary~\ref{cor-one-pole}, $\mathcal V_C=0$.
\end{remark}

\section{What remains open}\label{sec-open}
The method needs one family in each parameter space whose new part has no vector with finite orbit, and it constructs such families by moving one branch point (or one pole) of a cyclic or Artin--Schreier cover. For covers of odd prime degree $\ge5$ by curves of positive genus, for triple covers of genus one, and for covers of degree at most $2g-2$ beyond double and triple covers, no such family is constructed here; a three-point cubic family of genus one can be isotrivial, and then the size-two Jordan block is absent. The same happens for the double covers with a single pole in characteristic $2$, where only the variable part, and with it $\mathcal V_C$, is shown to vanish. For a special cover the sign of $\int_Xv^2$ on $\mathcal V_C$ is open, and the generic vanishing gives no information about it.

\section*{Authorship and checks}
The results were found and proved by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in two research runs on Grothendieck's cote~44. The first, on 21 November 2026, proved Theorem~\ref{thm-B} with Lemma~\ref{lem-fixed}, Theorems~\ref{thm-kummer} and~\ref{thm-as} for $d=1$, Corollaries~\ref{cor-rational-tame}, \ref{cor-hyperelliptic}, \ref{cor-rational-all} and~\ref{cor-double-char2}, Theorem~\ref{thm-triple}(a), (c), and (b) for the balanced bundle, Proposition~\ref{prop-composite} and Theorem~\ref{thm-high-degree}. Within that run each of these results was checked by two or three whole-proof readings by other agents of the same run, and the theorem on cyclic covers also by an independent re-proof made before its draft was read. The second run, on 21 and 22 November 2026, proved the decomposition of the incidence kernel in Section~\ref{sec-fourfolds}, Theorem~\ref{thm-triple}(b) for every other bundle, Theorems~\ref{thm-kummer} and~\ref{thm-as} for $d\ge2$, Corollary~\ref{cor-conductor}, Lemma~\ref{lem-variable-kernel} and Corollary~\ref{cor-one-pole}. There each result was checked by one or two whole-proof readings by other agents of that run, except the decomposition of the incidence kernel, which only its author reread.

Claude Opus~5.5 (Anthropic) at effort max wrote this paper on 16 December 2026 from the texts of the two runs: the title, the abstract and every section. It stated the local monodromy arguments of the runs as Lemmas~\ref{lem-mackey}, \ref{lem-mc}, \ref{lem-ft} and~\ref{lem-as-charts}, combined the cyclic and the Artin--Schreier families of the runs into Theorems~\ref{thm-kummer} and~\ref{thm-as}, and replaced the appeal of the second run to the irreducibility of the conductor strata in characteristic two by the space of reduced equations of Corollary~\ref{cor-conductor}. It checked these cited statements against their sources: Theorem~5 of cote~44 on the scan; in SGA~7, XV~3.4 and XVIII 5.2.2, 5.3.3--5.3.5, 6.2, 6.3 and 6.7.2; in Katz's corrected manuscripts, Corollary~3.3.6 and 5.1.1--5.1.7 of \cite{KatzRLS} and 7.3.3--7.3.9, Corollary~7.4.3.1 and Theorem~7.4.4 of \cite{KatzESDE}; Wood's Theorem~2.1 and table~(1); Deligne and Mumford's Corollary~(1.7) and their \S3; K\"unnemann's Theorem~5.2; Proposition~17.1, Theorem~17.3 and Corollaries~17.4 and~17.5 of Tome~II.B; and Propositions~10.1 and~10.2 and Theorem~E of \cite{E02}. It recomputed by hand the rank $r=\int_Ah^n-C_n$, the Leray computation, the genera and the integral closures of the families, the different exponents in Lemma~\ref{lem-as-charts}, the inverse of $L_\lambda$, the fixed term in Lemma~\ref{lem-fixed} with its factor $\gamma_C!$, and the sign of the axis term, and it read the whole paper.

No human has checked this work, and none of it is formalized. The text is dedicated to the public domain under CC0~1.0.

\end{document}